\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\co}{conv}
\newcommand{\familyX}{\mathcal{X}}
\newcommand{\familyD}{\mathcal{D}}
\newcommand{\familyZ}{\mathcal{Z}}
\newcommand{\orth}{\mathbb R_{\geq 0}^{3}}

\title{The maximum number of minimum dominating sets\\
in a tree of given domination number}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(M(g)\) be the largest number of minimum dominating sets in a tree
of domination number \(g\). We prove that for every \(k\geq 8\),
\(M(2k+1)=5^k+3^k\) and
\(M(2k+2)=11\cdot 5^{k-1}+7\cdot 3^{k-1}\).
This proves optimality of the odd construction of Petr, Portier and
Versteegen and improves their even construction. Both formulas fail at
\(k=7\). We reduce the counting problem to three bilinear operations
on triples of integers. Two convex hulls for each type and parity
suffice to propagate the contributions of powers of \(5\) and \(3\)
separately. The proof includes a complete integer verification of the
finite closure conditions and gives the exact values for \(g\leq 16\).
\end{abstract}



\section{Introduction}

A dominating set of a graph is a set of vertices such that every vertex
outside the set has a neighbor in it. Write \(\gamma(T)\) for the least
cardinality of a dominating set of \(T\), and \(d(T)\) for the number of
dominating sets of that cardinality. We consider finite nonempty trees
and put
\[
 M(g)=\max\{d(T)\mid T\text{ is a tree with }\gamma(T)=g\}
 \qquad (g\geq 1).
\]
The order of \(T\) is unrestricted. For example, attaching one new
leaf to each vertex of a tree on \(g\) vertices gives \(2^g\) minimum
dominating sets. Each consists of one endpoint of each new edge, and
all such choices work.

Early exponential bounds for forests were obtained by Edwards,
MacGillivray and Nasserasr~\cite{EMN} and by Alvarado, Dantas, Mohr
and Rautenbach~\cite{ADMR}. Petr, Portier and
Versteegen~\cite[Theorems 1.2 and 2.11 in the preprint]{PPV}
proved the upper bound \(5^{g/2}\) for forests and constructed trees
giving
\[
 M(2k+1)\geq 5^k+3^k,\qquad
 M(2k+2)\geq 2\cdot 5^k+3^k.
\]
Thus the exponential growth rate is known. The finite extremum depends
on how the choices in different branches interact at a common vertex.

\begin{theorem}\label{thm:main}
For every integer \(k\geq 8\),
\begin{align*}
 M(2k+1)&=5^k+3^k,\\
 M(2k+2)&=11\cdot 5^{k-1}+7\cdot 3^{k-1}.
\end{align*}
\end{theorem}

In the odd construction of~\cite{PPV}, a hub has one leaf neighbor
and \(k\) pendant paths of length five. Each path gives five choices when
the hub is selected and three when it is omitted. For the even
construction we replace one path by a branch giving eleven and seven
choices, respectively, at the cost of one additional selected vertex.
This improves the previous even lower bound by
\(5^{k-1}+4\cdot 3^{k-1}\).
Section~\ref{sec:construction} gives the counts. The small values in
Table~\ref{tab:small} show that the threshold in Theorem~\ref{thm:main}
is sharp for each parity.

The distinction between the two possible choices at the hub also
guides the upper bound. Rote~\cite[Sections 6.2--6.4]{Rote} used
convex sets closed under a bilinear operation to bound the number of
inclusion-minimal dominating sets in a tree of given order. Here we
count sets of minimum cardinality and index the recursion by the number
of vertices needed when the root can receive domination from outside.
The triples that arise have three different composition laws.

To retain the smaller exponential term, we use a sum of two scaled
convex hulls. As the cost increases by \(2h\) from a fixed base of the
same parity, the two coefficients are \(5^h-3^h\) and \(3^h\).
Their sum and the second coefficient are both multiplicative in the
sense that adding the increments multiplies the corresponding factors.
Section~\ref{sec:certificate} uses this identity to reduce the induction
to pairs of inputs of cost at most \(18\). The appendix supplies the
integer calculation for this finite step.

\section{Rooted counts and their composition}\label{sec:rooted}

For a tree rooted at \(x\), minimize the cardinality of a vertex set
under each of the following three requirements. The lower-case letter
denotes the minimum and the upper-case letter the number of minimizers.
\[
\begin{array}{ccl}
 \text{size}&\text{count}&\text{requirement}\\ \hline
 p&P&\text{dominate every vertex except possibly }x,\\
 m&N&\text{dominate the whole tree},\\
 a&A&\text{dominate the whole tree and select }x.
\end{array}
\]
We call \(p\) the \emph{cost} and \((P,N,A)\) the \emph{rooted triple}.
In particular, \(m=\gamma(T)\) and \(N=d(T)\). Adding \(x\) to a set
attaining \(p\) shows that \(p\leq m\leq a\leq p+1\). There are three
types, given by
\[
\begin{array}{c|ccc}
 &p&m&a\\ \hline
 X&p&p&p\\
 Y&p&p&p+1\\
 Z&p&p+1&p+1
\end{array}
\]

Index the child subtrees by \(i\), rooting each at the child. Selecting
\(x\) gives \(a=1+\sum_i p_i\) and \(A=\prod_i P_i\).
Omitting \(x\) and allowing external domination of \(x\) gives least
size \(\sum_i m_i\) and count \(\prod_i N_i\). Hence
\[
 p=\min\left\{1+\sum_i p_i,\ \sum_i m_i\right\},
 \qquad
 \sum_i m_i=\sum_i p_i+\#\{i\mid i\text{ has type }Z\}.
\]
A \(Z\) child therefore makes the root \(X\). In the absence of a
\(Z\) child the root must be omitted at size \(p\). It can then be
dominated precisely when some child admits an ordinary minimum set
containing its root, that is, when there is an \(X\) child. This gives
type \(Y\). The root is \(Z\) precisely when all children are \(Y\),
including the case of no children. In particular a leaf is \(Z\) of
cost zero with triple \(L=(1,1,1)\). Every \(X\) has positive cost,
as does every \(Y\) since it has an \(X\) child.

\subsection{Forests}

For a forest of rooted components of types \(X,Y\), add their costs and
define the forest triple by
\begin{equation}\label{eq:forest}
 (u,v,c)=
 \left(\prod_i P_i,\ \prod_i N_i,\ \prod_i N_i-\prod_i(N_i-B_i)\right),
 \qquad
 B_i=\begin{cases}
 A_i &\text{for type }X,\\
 0   &\text{for type }Y.
 \end{cases}
\end{equation}
The last coordinate counts ordinary minimum choices that select at least
one component root. The empty forest gives \(E=(1,1,0)\), and a single
\(X\) gives its rooted triple. Since \(p_i=m_i\) in these components,
we have \(P_i\geq N_i\) and \(u\geq v\geq c\geq 0\).

If the children of a \(Y\) root form a forest with triple \((u,v,c)\),
then the root has the same cost as the forest and rooted triple
\((v,c,u)\). Indeed, omitting the root gives \(v\) choices of minimum
size, of which \(c\) dominate it. Selecting the root gives \(u\)
choices at the larger size. As a single forest component this \(Y\)
therefore contributes \((v,c,0)\).

\subsection{Three bilinear maps}

For \(d=(u,v,c)\) and \(z=(q,r,b)\) define
\begin{equation}\label{eq:maps}
\begin{aligned}
 H(d,z)&=\bigl(uq,\,vr,\,vr-(v-c)(r-b)\bigr),\\
 J(d,z)&=\bigl(uq+vr,\,uq+vb+c(r-b),\,uq\bigr),\\
 G(d,z)&=\bigl(cq,\,cr+uq+(v-c)b,\,vb\bigr).
\end{aligned}
\end{equation}

\paragraph{Union of forests.}
For two forest triples \(d,z\), the union has triple \(H(d,z)\)
by~\eqref{eq:forest}. Its cost is the sum of the input costs.

\paragraph{An \(X\) root with one \(Z\) child.}
Let \(z\) be the rooted triple of this child and \(d\) the forest triple
of the other children. Both selecting and omitting the new root attain
the sum of the input costs plus one. Selection gives \(uq\) choices.
Omission gives \(vr\) choices when the root can be dominated from
outside. Of these, \(vb\) select the \(Z\) child root and another
\(c(r-b)\) select some other child root while omitting the \(Z\) child
root. Thus the new rooted triple is \(J(d,z)\).

\paragraph{Adding a \(Y\) child to a \(Z\) root.}
Start with a \(Z\) tree of triple \(z\) and attach a new \(Y\) child
whose own child forest has triple \(d\). The cost increases by that
of the forest. The new child has rooted triple \((v,c,u)\), so the
external count becomes \(cq\) and the count with the old root selected
becomes \(vb\).

An ordinary minimum set omitting the old root spends one vertex more
than the sum of the ordinary minima of its child subtrees. Since all
children are \(Y\), selecting any child root uses this entire extra
vertex. Exactly one child root must therefore be selected. If it is
among the original children, there are \(c(r-b)\) choices. If it is
the new child, there are \(uq\) choices, since \(q\) counts the ordinary
minimum choices on the original child forest. Adding the \(vb\) sets
containing the old root gives \(G(d,z)\).

\begin{lemma}\label{lem:order}
Let
\[
 \mathcal C_D=\{(u,v,c)\mid u\geq v\geq c\geq 0\},\qquad
 \mathcal C_Z=\{(q,r,b)\mid q\geq 0,\ r\geq b\geq 0\}.
\]
The maps \(H\colon\mathcal C_D\times\mathcal C_D\to\mathcal C_D\),
\(J\colon\mathcal C_D\times\mathcal C_Z\to\mathcal C_D\) and
\(G\colon\mathcal C_D\times\mathcal C_Z\to\mathcal C_Z\) are coordinatewise nondecreasing
in each argument.
\end{lemma}

\begin{proof}
The identity
\[
 vr-(v-c)(r-b)=vb+c(r-b)=cr+(v-c)b
\]
gives a quantity between \(0\) and \(vr\). Its two expanded expressions
have nonnegative coefficients in the first and second arguments,
respectively, when the other argument is fixed. This proves the claims
for \(H\) and \(J\). The middle coordinate of \(G\) can be written
as \(c(r-b)+uq+vb\), which is at least \(vb\) and is nondecreasing
in \(d\). The expression in~\eqref{eq:maps} is nondecreasing in \(z\).
The remaining coordinates are products of nonnegative entries.
\end{proof}

\section{The two extremal constructions}\label{sec:construction}

We first compute the lower bounds, since the same triples enter the
upper bound. All path lengths count edges. A path of length two
starting at an attachment vertex leaves a rooted edge beyond that
vertex, of type \(X\), cost one and triple \(J(E,L)=(2,2,1)\).
A forest of \(i\) such rooted edges has triple
\begin{equation}\label{eq:Ui}
 U_i=(2^i,2^i,2^i-1),\qquad U_0=E.
\end{equation}

Start a branch at a hub \(x\) with the path \(x,y,z,w\), and extend
\(i\) paths of length two from \(w\), where \(i=1\) or \(2\).
These extensions share only \(w\) and use new vertices otherwise.
Orient the edges away from \(x\). The vertex \(w\) has type \(Y\)
and cost \(i\), and \(z\) has type \(Z\) and the same cost.
The branch rooted at \(y\) has type \(X\). Applying~\eqref{eq:maps}
gives
\[
\begin{array}{c|c|c|c}
 i & \text{triple at }z & \text{triple at }y &\text{cost at }y\\
   &G(U_i,L)&J(E,G(U_i,L))&\\ \hline
 1 &(1,4,2)&(5,3,1)&2\\
 2 &(3,8,4)&(11,7,3)&3
\end{array}
\]
Call the first branch a path and the second a fork.

Give \(x\) one leaf and \(k\) branches. The leaf is its unique \(Z\)
child. If the branch forest has triple \((u,v,c)\), the hub has triple
\[
 J((u,v,c),L)=(u+v,u+v,u).
\]
Its cost is one plus the sum of the branch costs and equals the
domination number. The \(u\) minimum sets selecting \(x\) and the \(v\)
omitting it account for the two terms in each of the following counts.
\[
\begin{array}{l|c|c}
 \text{Branches at }x&\gamma(T)&d(T)\\ \hline
 k\text{ paths}&2k+1&5^k+3^k\\
 k-1\text{ paths and one fork}&2k+2&11\cdot 5^{k-1}+7\cdot 3^{k-1}
\end{array}
\]
The first tree is the odd construction of~\cite{PPV}. This proves
both lower bounds in Theorem~\ref{thm:main}.

\section{An exact recursion for the maximum}\label{sec:reduction}

For sets \(S,K\) of triples write \(S\preceq K\) if every element
of \(S\) is coordinatewise at most some element of \(K\). For a map
\(F\) of two triples, \(F(S,K)\) denotes the set of its values on
\(S\times K\).

We use three families of finite sets \(\familyX_n,\familyD_n,\familyZ_n\) indexed by
cost. Start with \(\familyX_0=\varnothing\), \(\familyD_0=\{E\}\), \(\familyZ_0=\{L\}\).
For \(n\geq 1\) compute the sets in the order displayed below.
\begin{equation}\label{eq:rec}
\begin{aligned}
 \familyX_n&=\bigcup_{i=0}^{n-1} J(\familyD_i,\familyZ_{n-1-i}),\\
 \familyD_n&=\bigcup_{i=1}^{n} H(\familyX_i,\familyD_{n-i}),\\
 \familyZ_n&=\bigcup_{i=1}^{n} G(\familyD_i,\familyZ_{n-i}).
\end{aligned}
\end{equation}
Only the second and third lines can use an input of cost \(n\), and
that input has already been computed.

\begin{proposition}\label{prop:reduction}
At cost \(n\), the sets of all rooted triples of types \(X,Z\) are
dominated under \(\preceq\) by \(\familyX_n,\familyZ_n\), respectively.
The set of all forest triples of \(X,Y\) components is dominated by
\(\familyD_n\). Every element of each of the three computed sets is
realizable at its indicated cost and type. For \(\familyD_n\) the realizing
forest can be taken to have only \(X\) components.
\end{proposition}

\begin{proof}
For realizability, induct in the order of~\eqref{eq:rec}, starting
with the empty forest and the leaf. The constructions for \(J\) and
\(H\) give the first two lines directly. In the third line a forest
realizing a member of \(\familyD_i\) is nonempty since \(i\geq 1\).
Placing a new root over its \(X\) components gives a \(Y\) tree, so
the attachment defining \(G\) is valid. In each operation we use
disjoint copies of the input trees.

For domination, induct on the number of vertices, treating trees
before forests of the same order. For an \(X\) root with exactly one
\(Z\) child, apply the first line of~\eqref{eq:rec} to bounds for its
two smaller inputs and use Lemma~\ref{lem:order}.

Suppose an \(X\) root has at least two \(Z\) children. Its omission
costs strictly more than its selection, so all three counts equal
\(\prod_i P_i\). In the child forest replace each \(Z\) component
by its own child forest, consisting of \(Y\) components. At a \(Z\)
root with children indexed by \(j\) we have
\[
 p=\sum_j m_j=\sum_j p_j,\qquad P=\prod_j N_j\leq\prod_j P_j.
\]
Thus the resulting forest has cost \(n-1\) and first coordinate at
least \(\prod_i P_i\). It has fewer vertices than the original tree.
For a dominating triple \(d=(u,v,c)\in\familyD_{n-1}\), the triple
\(J(d,L)=(u+v,u+v,u)\in\familyX_n\) bounds all three counts.

For a \(Z\) root start with the leaf and attach its \(Y\) children
in any order. The child forest of each such \(Y\) has positive cost
and fewer vertices than the original tree. Use its inductive bound
in \(\familyD_i\) and apply \(G\) to the current bound for the \(Z\) root.
The last line of~\eqref{eq:rec} and monotonicity justify each step.

Finally, replacing a \(Y\) component of a forest by its child forest
changes its contribution from \((v,c,0)\) to \((u,v,c)\), with
\(u\geq v\geq c\geq 0\). This preserves cost and can only increase
the forest triple by monotonicity of \(H\). Each replacement decreases
the number of vertices. Once only \(X\) components remain, apply the
tree bounds and combine them by \(H\), starting with \(E\).
\end{proof}

\begin{corollary}\label{cor:exact}
For each \(n\geq 1\),
\[
 M(n)=\max\{v\mid (u,v,c)\in\familyX_n\}.
\]
\end{corollary}
\begin{proof}
Root any tree of order at least two at a neighbor of a leaf. It has
a \(Z\) child and hence type \(X\), with cost equal to its domination
number. Proposition~\ref{prop:reduction} gives the upper bound and
realizability gives the reverse inequality. The one-vertex tree adds
only the value \(1\) at \(n=1\), whereas \(J(E,L)\in\familyX_1\) gives \(2\).
\end{proof}

\subsection{The initial range}

For \(t\in\{X,D,Z\}\), let \(S_t(n)\) be the list obtained by
starting from the same initial sets and using~\eqref{eq:rec} with
only the coordinatewise maximal points retained after each line.
Keep one copy of each such point. Lemma~\ref{lem:order} shows
inductively that each list dominates the corresponding unpruned set.
It is also a subset of that set. Thus the maximum second coordinate
in \(S_X(n)\) still equals \(M(n)\).

\begin{table}[htbp]
\centering
\caption{Sizes of the three lists and the resulting maxima.
The columns \(X,D,Z\) give \(\lvert S_t(n)\rvert\) for the indicated
type \(t\).}\label{tab:small}
\begin{tabular}{r|rrr|r@{\qquad\qquad}r|rrr|r}
 \(n\)&\(X\)&\(D\)&\(Z\)&\(M(n)\)&
 \(n\)&\(X\)&\(D\)&\(Z\)&\(M(n)\)\\ \hline
 1&1&1&1&2   &9 &22&47&23&808\\
 2&2&2&1&4   &10&26&54&21&1696\\
 3&3&4&2&8   &11&33&78&35&3568\\
 4&3&7&4&18  &12&19&76&18&7684\\
 5&7&14&8&40 &13&22&54&15&17042\\
 6&12&20&8&84&14&9&63&11&36362\\
 7&15&30&18&176&15&5&31&10&80408\\
 8&15&36&18&372&16&5&30&10&177858
\end{tabular}
\end{table}

The first loop in Appendix~\ref{app:code} computes Table~\ref{tab:small}.
In particular,
\begin{align*}
 M(15)&=80408>5^7+3^7=80312,\\
 M(16)&=177858>11\cdot5^6+7\cdot3^6=176978.
\end{align*}

\section{A convex certificate for all larger costs}\label{sec:certificate}

Write \(\co V\) for the convex hull of \(V\). We use Minkowski
addition of sets and multiplication of sets by nonnegative scalars.
All convex hulls used as inputs lie in the appropriate cones of
Lemma~\ref{lem:order}. If \(S\preceq\co V\) and
\(S'\preceq\co W\), then for each applicable map \(F\) in
\eqref{eq:maps},
\begin{equation}\label{eq:bilinear}
 F(S,S')\preceq\co F(V,W).
\end{equation}
Indeed, first increase each input to a dominating convex combination.
Bilinearity gives a convex combination of the pairwise images, with
weights equal to the products of the input weights.

\subsection{The bounding sets}

For \(e\in\{0,1\}\) and \(k\geq 1\) set
\begin{equation}\label{eq:ab}
\begin{aligned}
 (a_{2k},b_{2k}(e))&=(5^k,e\,3^k),\\
 (a_{2k+1},b_{2k+1}(e))&=(11\cdot5^{k-1},e\,7\cdot3^{k-1}).
\end{aligned}
\end{equation}
For a fixed \(e\) abbreviate \(b_j(e)\) to \(b_j\) and put
\[
 T_j=(a_{j-1}+b_{j-1},\,a_{j-1}+b_{j-1},\,a_{j-1})
 \qquad (j\geq 3).
\]
When \(e=1\), this is the triple of the hub of cost \(j\) in
Section~\ref{sec:construction}. Taking \(e=0\) deletes the contribution
from omitting the hub.

For each base cost \(s\in\{17,18\}\), use \(U_i\) from~\eqref{eq:Ui}
and form the following lists, with \(T_j\) and \(R_i\) evaluated
at the same \(e\) throughout.
\begin{equation}\label{eq:lists}
\begin{aligned}
 R_i&=J(U_i,G(T_{s-1-i},L)) \qquad (i=0,1),\\
 V_X(s,e)&=\{R_0,R_1,T_s\},\\
 V_D(s,e)&=V_X(s,e)\cup\{(a_s,b_s,b_s)\},\\
 V_Z(s,e)&=\{G(U_i,G(T_{s-i},L))\mid 1\leq i\leq 3\}\\
         &\hspace{1.6em}{}\cup\{G(R_1,L),G(T_s,L)\}.
\end{aligned}
\end{equation}
The extra point of \(V_D(s,1)\) records the branch forest of
cost \(s\) from the constructions. Its third coordinate is increased
to the second, allowing every ordinary minimum choice to count toward
dominating the parent. Since \(0\leq b_j\leq a_j\),
Lemma~\ref{lem:order} places all the listed points in the required
cones.

Write \(C_t(s,e)=\co V_t(s,e)\). For \(n\geq 17\), write uniquely
\(n=s+2h\), with \(s\in\{17,18\}\) and \(h\geq 0\). Define
\begin{equation}\label{eq:K}
 K_t(n,e)=(5^h-e\,3^h)C_t(s,0)+e\,3^h C_t(s,1).
\end{equation}
The two points in the scaled hulls may be chosen independently. Our
goal is domination by \(K_t(n,1)\). We need \(K_t(n,0)\) for products
in which at least one of the two input terms carries only the powers
of \(5\).

\subsection{Finite closure}

The following table encodes~\eqref{eq:rec}. The left and right input
types are \(u,v\), the output cost for input costs \(i,j\) is
\(i+j+\delta\), and \(i_0\) is the smallest admissible left cost.
\begin{equation}\label{eq:rules}
\begin{array}{c|cc|c|cc}
 t&u&v&F&\delta&i_0\\ \hline
 X&D&Z&J&1&0\\
 D&X&D&H&0&1\\
 Z&D&Z&G&0&1
\end{array}
\end{equation}
For a type \(u\) and cost \(0\leq i\leq18\), the permitted pairs
\((e,x)\) are given by
\[
 \begin{cases}
 e=1,\quad x\in S_u(i),& i<17,\\
 e\in\{0,1\},\quad x\in V_u(i,e),& i=17,18.
 \end{cases}
\]

\begin{lemma}[Finite closure]\label{lem:finite}
In each row of~\eqref{eq:rules}, take \(i_0\leq i\leq18\) and
\(0\leq j\leq18\). Let \((e,x)\) and \((f,y)\) be permitted pairs
for the respective types and costs. Whenever \(n=i+j+\delta\geq17\),
\begin{equation}\label{eq:closure}
 \{F(x,y)\}\preceq K_t(n,ef).
\end{equation}
\end{lemma}

\begin{proof}
We give the reduction to integer comparisons and the results of the
calculation. Write \(z=F(x,y)\), \(n=s+2h\) and \(V_\ell=V_t(s,\ell)\).
For \(w\in\orth\), let
\(\sigma_\ell(w)=\max_{v'\in V_\ell}w\cdot v'\).
The necessary and sufficient inequalities for~\eqref{eq:closure} are
\begin{equation}\label{eq:test}
 w\cdot z\leq
 (5^h-ef\,3^h)\sigma_0(w)+ef\,3^h\sigma_1(w)
 \qquad(w\in\orth).
\end{equation}

Indeed, put \(K=K_t(n,ef)\). The right side of~\eqref{eq:test}
is the maximum of \(w\cdot x'\) on \(K\), and this maximum is unchanged
on \(B=K-\orth\) for \(w\geq0\). Thus membership in \(B\) implies
the inequalities. Conversely, \(B\) is convex and closed, since \(K\)
is compact and the orthant is closed. If \(z\notin B\), choose a
nearest point \(p'\) of \(B\) to \(z\), restricting the minimization
to a sufficiently large closed ball. Minimizing along the segment from
\(p'\) to each \(x'\in B\) yields
\[
 w\cdot(x'-p')\leq0,\qquad w=z-p'.
\]
Every coordinatewise decrease of \(p'\) lies in \(B\), so \(w\geq0\).
But \(w\cdot z=w\cdot p'+\lVert w\rVert^2>w\cdot p'\), contradicting
\eqref{eq:test}. This proves the equivalence.

To obtain a finite set of directions, form a list of the three
coordinate vectors and all differences of pairs of points within
\(V_0\) and within \(V_1\). Take the cross product of each pair of
list entries. Discard zero vectors and vectors with both positive and
negative coordinates. Choose the nonnegative sign for the others and
divide each by the greatest common divisor of its coordinates.
Remove duplicates.

To see that these directions suffice, normalize nonzero \(w\geq0\)
by \(w_1+w_2+w_3=1\). Each nonzero difference \(d\) used above gives
a plane \(w\cdot d=0\). These planes subdivide the triangle of
normalized directions into polygons. On each closed polygon both
support functions are linear, since the ordering of the linear forms
is fixed in the interior and a tie on the boundary leaves the maximum
unchanged. Hence it suffices to check the vertices of the polygons.
Each vertex lies on two independent planes through the origin from
the subdivision or the boundary of the orthant. Their normals occur
in the list, so their cross product represents the required ray.
Homogeneity removes the normalization.

The program in Appendix~\ref{app:code} evaluates~\eqref{eq:test}
with integer arithmetic. For the initial lists it sorts distinct
triples in decreasing lexicographic order. Every earlier triple then
has first coordinate at least the current one. It suffices to check
the remaining coordinates against earlier retained triples, since
each discarded triple is dominated by a retained one. The program
then enumerates the permitted input pairs, skips outputs below cost
\(17\), and tests every retained direction. Table~\ref{tab:checks}
gives the resulting counts. No test fails.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Verification of Lemma~\ref{lem:finite}. The two columns
headed by \(ef\) count indexed input pairs before the loop over
directions.}\label{tab:checks}
\begin{tabular}{c|rr|r|r}
 \(t\)&\(ef=0\)&\(ef=1\)&Comparisons&Violations\\ \hline
 \(X\)&7352&106626&2393538&0\\
 \(D\)&5024&96820&5854396&0\\
 \(Z\)&7342&101702&10348926&0
\end{tabular}
\end{table}

\subsection{Propagation to arbitrary costs}

\begin{lemma}\label{lem:all}
For every \(n\geq17\),
\[
 \familyX_n\preceq K_X(n,1),\qquad
 \familyD_n\preceq K_D(n,1),\qquad
 \familyZ_n\preceq K_Z(n,1).
\]
\end{lemma}

\begin{proof}
Induct on the output cost, using the order \(X,D,Z\) at each cost.
For costs below \(17\) we already have domination by the convex hulls
of the lists \(S_t\). Fix a row of~\eqref{eq:rules} and consider an
output of cost \(N=I+J'+\delta\geq17\). Reduce the two input costs
by writing
\[
 I=i+2\ell,\qquad J'=j+2m.
\]
If \(I<17\), take \(i=I\) and \(\ell=0\). Otherwise choose
\(i\in\{17,18\}\) of the parity of \(I\). Use the same convention
for \(J'\). Then \(i\geq i_0\) and \(n=i+j+\delta\geq17\), since
either one reduced input is at least \(17\) or \(n=N\). Thus
\[
 n=s+2h,\qquad N=s+2(h+\ell+m)
\]
for the same base \(s\).

By the inductive bounds, the first input is dominated by a sum of
convex combinations of permitted points \(x\) at cost \(i\), with
one combination for each index \(e\) and coefficients
\[
 \lambda_0=5^\ell-3^\ell,\qquad \lambda_1=3^\ell.
\]
For \(i<17\) the first coefficient is zero and we use only the list
\(S_u(i)\) with index \(1\). Similarly the second input has coefficients
\(\mu_0=5^m-3^m\) and \(\mu_1=3^m\) at cost \(j\).
All dominating sums lie in the appropriate cones.

Apply monotonicity and expand by bilinearity as in~\eqref{eq:bilinear}.
For each \(e,f\) with nonzero weight this gives a convex combination
of images \(F(x,y)\) multiplied by \(\lambda_e\mu_f\).
Lemma~\ref{lem:finite} bounds every image in that combination by a
point of \(K_t(n,ef)\). Convexity allows us to average these bounds.
Consequently the output is dominated by a point of
\[
 \sum_{e,f\in\{0,1\}}\lambda_e\mu_f K_t(n,ef).
\]
Let \(\alpha_e\) be the total coefficient of \(C_t(s,e)\) after
expanding this sum by~\eqref{eq:K}. Only the pair \((1,1)\)
contributes to \(\alpha_1\), so
\begin{align*}
 \alpha_1&=3^h\lambda_1\mu_1=3^{h+\ell+m},\\
 \alpha_0&=5^h(\lambda_0+\lambda_1)(\mu_0+\mu_1)-\alpha_1
           =5^{h+\ell+m}-3^{h+\ell+m}.
\end{align*}
For a nonempty convex set \(C\) and nonnegative \(a,b\), the identity
\(aC+bC=(a+b)C\) follows by taking a weighted average when
\(a+b>0\), and is immediate otherwise.
The displayed sum of sets is therefore \(K_t(N,1)\). This proves
each line of the induction, including those with an input of cost
\(N\) from a preceding line.
\end{proof}

\section{Evaluation of the upper bound}\label{sec:upper}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let \(\pi_2\) be projection onto the second coordinate. With \(e\)
fixed in~\eqref{eq:ab}, we have
\[
 G(T_j,L)=
 \bigl(a_{j-1},\,2(a_{j-1}+b_{j-1}),\,a_{j-1}+b_{j-1}\bigr).
\]
Substitution in~\eqref{eq:lists} gives
\begin{align*}
 \pi_2(R_0)&=2a_{s-2}+b_{s-2},\\
 \pi_2(R_1)&=5a_{s-3}+3b_{s-3}=a_{s-1}+b_{s-1}.
\end{align*}
Successive ratios for \(a_j\) alternate between \(11/5\) and
\(25/11\), both greater than \(2\). For \(e=1\) the corresponding
ratios for \(b_j\) are \(7/3\) and \(9/7\), both greater than \(1\).
For \(e=0\) all \(b_j\) vanish. It follows that
\(\pi_2(R_0)\leq\pi_2(R_1)=\pi_2(T_s)\). Thus \(T_s\) attains the
maximum of \(\pi_2\) on \(C_X(s,e)\) for either \(e\).

Write \(n=s+2h\geq17\). By Corollary~\ref{cor:exact} and
Lemma~\ref{lem:all},
\begin{align*}
 M(n)&\leq\max_{x\in K_X(n,1)}\pi_2(x)\\
     &=(5^h-3^h)a_{s-1}+3^h\bigl(a_{s-1}+b_{s-1}(1)\bigr)\\
     &=a_{n-1}+b_{n-1}(1).
\end{align*}
Equation~\eqref{eq:ab} gives the claimed values for the two parities,
and the trees in Section~\ref{sec:construction} attain them.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}

\appendix
\section{Integer verification of the finite closure conditions}\label{app:code}

The following program runs under Python 3.9 or later and uses only the
standard library. Save the listing as \texttt{check.py} and run
\texttt{python3 check.py}. No input files are needed. The first
sixteen rows give \(n\), the three list sizes in the order \(X,D,Z\),
and \(M(n)\). The final three rows give the type, the two input counts
and the comparison count in Table~\ref{tab:checks}. A failed comparison
raises an exception giving the type, costs, indices, input triples,
direction and bound. In \texttt{tests}, the argument \texttt{e} is
the product of the two input indices.

\begingroup
\small
\begin{verbatim}
"""Integer verification of the finite closure conditions."""
from functools import lru_cache
from itertools import combinations, product
from math import gcd

E = (1, 1, 0)
L = (1, 1, 1)
U = [E, (2, 2, 1), (4, 4, 3), (8, 8, 7)]


def J(d, z):
    p, m, c = d
    q, r, b = z
    return p*q + m*r, p*q + m*b + c*(r-b), p*q


def H(d, f):
    p, m, c = d
    q, r, b = f
    return p*q, m*r, m*r - (m-c)*(r-b)


def G(d, z):
    p, m, c = d
    q, r, b = z
    return c*q, c*r + p*q + (m-c)*b, m*b


# (output, left, right, operation, cost increment, first allowed left cost)
rules = [('X', 'D', 'Z', J, 1, 0),
         ('D', 'X', 'D', H, 0, 1),
         ('Z', 'D', 'Z', G, 0, 1)]


def maximal(points):
    out = []
    for p, m, c in sorted(set(points), reverse=True):
        if not any(r >= m and b >= c for q, r, b in out):
            out.append((p, m, c))
    return out


small = {('D', 0): [E], ('Z', 0): [L]}
for n in range(1, 17):
    for t, u, v, op, delta, lo in rules:
        small[t, n] = maximal(op(x, y)
                              for i in range(lo, n-delta+1)
                              for x in small[u, i]
                              for y in small[v, n-delta-i])
    print(n, *(len(small[t, n]) for t in 'XDZ'),
          max(x[1] for x in small['X', n]))


def pair(n, e):
    k = n // 2
    if n % 2:
        return 11*5**(k-1), e*7*3**(k-1)
    return 5**k, e*3**k


def T(n, e):
    a, b = pair(n-1, e)
    return a+b, a+b, a


def vertices(t, n, e):
    if n < 17:
        return small[t, n]
    x = [J(U[i], G(T(n-1-i, e), L)) for i in (0, 1)] + [T(n, e)]
    if t == 'X':
        return x
    if t == 'D':
        a, b = pair(n, e)
        return x + [(a, b, b)]
    return ([G(U[i], G(T(n-i, e), L)) for i in (1, 2, 3)]
            + [G(d, L) for d in x[1:]])


def dot(u, v):
    return u[0]*v[0] + u[1]*v[1] + u[2]*v[2]


@lru_cache(None)
def tests(t, n, e):
    s = 17 + (n-17) % 2
    h = (n-s) // 2
    V = [vertices(t, s, f) for f in (0, 1)]
    dirs = [(1, 0, 0), (0, 1, 0), (0, 0, 1)]
    for points in V:
        for x, y in combinations(points, 2):
            dirs.append(tuple(a-b for a, b in zip(x, y)))
    result = set()
    for (a, b, c), (p, q, r) in combinations(dirs, 2):
        w = (b*r-c*q, c*p-a*r, a*q-b*p)
        if max(w) <= 0:
            w = tuple(-x for x in w)
        if min(w) < 0 or max(w) == 0:
            continue
        w = tuple(x // gcd(*w) for x in w)
        A, B = (max(dot(w, x) for x in points) for points in V)
        result.add((w, (5**h-e*3**h)*A + e*3**h*B))
    return result


def inputs(t, lo):
    for i in range(lo, 19):
        for e in ([1] if i < 17 else [0, 1]):
            for x in vertices(t, i, e):
                yield i, e, x


for t, u, v, op, delta, lo in rules:
    counts = [0, 0]
    comparisons = 0
    for (i, e, x), (j, f, y) in product(inputs(u, lo), inputs(v, 0)):
        n = i+j+delta
        if n < 17:
            continue
        z = op(x, y)
        counts[e*f] += 1
        bounds = tests(t, n, e*f)
        comparisons += len(bounds)
        for w, bound in bounds:
            if dot(w, z) > bound:
                raise ArithmeticError((t, i, j, e, f, x, y, w, bound))
    print(t, *counts, comparisons)
\end{verbatim}
\endgroup

\end{document}